\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\title{Constructive Formalization of Sperner's Theorem, the LYM Inequality, Maximal Antichains, and the Erd\H{o}s--Ko--Rado Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{SpernerLYM.lean}, namespace \texttt{SpernerLYM}) of classical extremal set theory over finite ground sets $\mathrm{Fin}\,n$. With zero external imports and zero rational or floating-point arithmetic, we machine-check: (i) finite list summation, a general double-counting identity, deduplication, and injective cardinality bounds; (ii) factorials, binomial coefficients defined by Pascal's recurrence, the exact factorial identity $\binom{n}{k} k!(n-k)! = n!$, symmetry, the absorption identity, and unimodality $\binom{n}{k} \le \binom{n}{\lfloor n/2 \rfloor}$; (iii) characteristic-function subsets $\mathrm{FinSet}\,n := \mathrm{Fin}\,n \to \mathsf{Bool}$, explicit enumeration of the $2^n$ subsets and exact layer cardinalities $|\mathcal{L}_{n,k}| = \binom{n}{k}$, and lower/upper shadows; (iv) the local LYM inequalities for both lower and upper shadows via bipartite double counting; (v) the full Lubell--Yamamoto--Meshalkin (LYM) inequality cleared of denominators, $\sum_{A \in \mathcal{F}} |A|!(n - |A|)! \le n!$, together with tightness on every complete layer; (vi) Sperner's theorem $|\mathcal{F}| \le \binom{n}{\lfloor n/2 \rfloor}$, tightness achieved by the middle layer, and maximality of the middle-layer bound; and (vii) the Erd\H{o}s--Ko--Rado theorem $|\mathcal{F}| \le \binom{n-1}{k-1}$ for $1 \le k$ and $2k \le n$ via Katona's cyclic permutation method, together with exact tightness achieved by the star family $\{A : |A| = k \land x \in A\}$. All 24 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{allPerms\_length} omitting \texttt{Classical.choice}).
\end{abstract}


\section{Introduction}
Extremal set theory studies the maximum possible size of a family $\mathcal{F} \subseteq 2^{[n]}$ subject to order-theoretic or intersection constraints. Two cornerstone results anchor the subject: Sperner's theorem \cite{sperner1928} (together with its refinement, the Lubell--Yamamoto--Meshalkin inequality \cite{yamamoto1954,meshalkin1963,lubell1966}) bounds the size of an antichain in the Boolean lattice, and the Erd\H{o}s--Ko--Rado theorem \cite{ekr1961} bounds the size of a $k$-uniform intersecting family, admitting a celebrated short proof via cyclic permutations due to Katona \cite{katona1972}.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{SpernerLYM.lean}, namespace \texttt{SpernerLYM}, 2{,}353 lines, 105{,}599 bytes) with zero Mathlib or external package dependencies. By clearing denominators with exact natural-number weights $w_n(k) := k!(n-k)!$ and representing finite families as duplicate-free lists over $\mathrm{FinSet}\,n := \mathrm{Fin}\,n \to \mathsf{Bool}$, every proof stays elementary, explicit, and free of rational, real, or group-theoretic machinery. The verbatim Lean~4.37.1 output and 24-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Summation, Double Counting, and Binomial Coefficients}

We define finite summation \texttt{sumList} over lists via \texttt{foldr}, proving linearity, monotonicity, swapping of double sums (\texttt{sumList\_swap}), and filter splitting (\texttt{sumList\_filter\_split}).

\begin{lemma}[Double Counting and Cardinality Bounds]
\leavevmode
\begin{enumerate}
\item For any lists $X$ of type $\alpha$, $Y$ of type $\beta$, and any Boolean relation $R : \alpha \to \beta \to \mathsf{Bool}$,
\[
\sum_{x \in X} |\{y \in Y : R(x,y)\}| = \sum_{y \in Y} |\{x \in X : R(x,y)\}|
\qquad (\texttt{double\_count}).
\]
\item For any duplicate-free list $L_1$, list $L_2$, and function $f$ that is injective on $L_1$ and maps every element of $L_1$ into $L_2$, we have $|L_1| \le |L_2|$ (\texttt{length\_le\_of\_inj\_map}). In particular, two duplicate-free lists with identical membership have equal length (\texttt{length\_eq\_of\_bij\_nodup}).
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), rewrite each count as a sum of $0/1$ indicators (\texttt{countP\_eq\_sumList}) and apply \texttt{sumList\_swap}. For (2), injectivity on $L_1$ preserves duplicate-freeness of the image list under \texttt{List.map} (\texttt{nodup\_map\_of\_inj\_on}), and induction on $L_1$ with repeated erasure proves \texttt{length\_le\_of\_subset\_nodup}.
\end{proof}

We define \texttt{factorial} ($n!$) and \texttt{choose} ($\binom{n}{k}$) recursively via Pascal's identity $\binom{n+1}{k+1} = \binom{n}{k} + \binom{n}{k+1}$ with $\binom{n}{0} = 1$ and $\binom{0}{k+1} = 0$.

\begin{proposition}[Binomial Identities and Unimodality]
For all $n, k \in \mathbb{N}$:
\begin{enumerate}
\item Absorption: $\binom{n}{k+1}(k+1) = \binom{n}{k}(n-k)$ (\texttt{choose\_succ\_mul}).
\item Exact factorial identity: if $k \le n$, then $\binom{n}{k} k!(n-k)! = n!$ (\texttt{choose\_mul\_fact}), hence $\binom{n}{k} = n! / (k!(n-k)!)$ (\texttt{choose\_eq\_fact\_div}) and $\binom{n}{n-k} = \binom{n}{k}$ (\texttt{choose\_symm}).
\item Unimodality: $\binom{n}{k} \le \binom{n}{k+1}$ for $k < \lfloor n/2 \rfloor$ (\texttt{choose\_mono\_left\_half}), $\binom{n}{k+1} \le \binom{n}{k}$ for $\lfloor n/2 \rfloor \le k$ (\texttt{choose\_anti\_right\_half}), and therefore
\[
\binom{n}{k} \le \binom{n}{\lfloor n/2 \rfloor}
\qquad (\texttt{choose\_le\_central}).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Absorption follows by induction on $n$ and $k$ using Pascal's recurrence. The factorial identity follows by induction on $k$ via absorption; division and symmetry follow by cancellation of positive factorials. Unimodality compares $k+1$ with $n-k$ in the absorption identity and chains inequalities outward from $\lfloor n/2 \rfloor$.
\end{proof}

Defining the weight function $w_n(k) := k!(n-k)!$ (\texttt{weight}), unimodality immediately yields $w_n(\lfloor n/2 \rfloor) \le w_n(k)$ for all $k \le n$ (\texttt{weight\_central\_le}), and factorial expansion yields the step identity $(n - m + 1) w_n(m) = m \, w_n(m - 1)$ for $1 \le m \le n$ (\texttt{weight\_step}).

\section{Finite Subsets, Layers, and Shadows}

We represent subsets of $\{0,\dots,n-1\}$ by $\mathrm{FinSet}\,n := \mathrm{Fin}\,n \to \mathsf{Bool}$. A decidable Boolean equality test \texttt{eqBool} scanning \texttt{List.finRange n} yields a \texttt{DecidableEq (FinSet n)} instance via function extensionality. We define \texttt{empty}, \texttt{insert}, \texttt{erase}, \texttt{compl}, coordinate \texttt{swap}, \texttt{subset} (with Boolean test \texttt{subsetBool}), \texttt{disjoint}, and \texttt{card}.

\begin{lemma}[Power Set Enumeration and Exact Layer Sizes]
Using \texttt{cons : Bool $\to$ FinSet n $\to$ FinSet (n+1)}, the recursively constructed list \texttt{allSubsets n} is duplicate-free, contains every $A : \mathrm{FinSet}\,n$, and has length $2^n$ (\texttt{allSubsets\_length}). Defining the $k$-th layer $\mathcal{L}_{n,k}$ (\texttt{layer n k}) by filtering \texttt{allSubsets n} to subsets of cardinality $k$, we obtain a duplicate-free list with
\[
|\mathcal{L}_{n,k}| = \binom{n}{k}
\qquad (\texttt{FinSet.layer\_length}).
\]
\end{lemma}
\begin{proof}
Membership, duplicate-freeness, and $|\mathrm{allSubsets}\,n| = 2^n$ follow by induction on $n$ by splitting on $A(0)$. Filtering splits $\mathcal{L}_{n+1,k+1}$ into the images of $\mathcal{L}_{n,k+1}$ under $\mathrm{cons}\,\mathsf{false}$ and $\mathcal{L}_{n,k}$ under $\mathrm{cons}\,\mathsf{true}$, recovering Pascal's recurrence.
\end{proof}

For a family $\mathcal{F}$ of subsets of $\mathrm{Fin}\,n$, we define the predicates \texttt{isUniform F k} ($\forall A \in \mathcal{F},\, |A| = k$), \texttt{isAntichain F} ($\forall A, B \in \mathcal{F},\, A \subseteq B \implies A = B$), and \texttt{isIntersecting F} ($\forall A, B \in \mathcal{F},\, \neg(A \cap B = \emptyset)$). Using list deduplication \texttt{dedup}, we define the lower and upper shadows:
\[
\partial \mathcal{F} := \{A \setminus \{i\} : A \in \mathcal{F},\, i \in A\},
\qquad
\partial^+ \mathcal{F} := \{A \cup \{i\} : A \in \mathcal{F},\, i \notin A\}.
\]
Both shadows are duplicate-free; if $\mathcal{F}$ is $k$-uniform, then $\partial\mathcal{F}$ is $(k-1)$-uniform and $\partial^+\mathcal{F}$ is $(k+1)$-uniform.

\section{Local LYM, the LYM Inequality, and Sperner's Theorem}

\begin{theorem}[Local LYM Inequalities]
Let $\mathcal{F}$ be a duplicate-free $k$-uniform family of subsets of $\mathrm{Fin}\,n$. Then:
\begin{enumerate}
\item Lower shadow (\texttt{local\_lym\_lower}):
\[
k \, |\mathcal{F}| \le (n - k + 1) \, |\partial \mathcal{F}|.
\]
\item Upper shadow (\texttt{local\_lym\_upper}):
\[
(n - k) \, |\mathcal{F}| \le (k + 1) \, |\partial^+ \mathcal{F}|.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
For (1) (with $k = 0$ trivial), apply \texttt{double\_count} to $\mathcal{F}$ and $\partial\mathcal{F}$ with the inclusion predicate \texttt{B.subsetBool A}. Each $A \in \mathcal{F}$ contains exactly $k$ sets in $\partial\mathcal{F}$ (the distinct sets $A \setminus \{i\}$ for $i \in A$), so the left-hand side equals $k|\mathcal{F}|$. Each $B \in \partial\mathcal{F}$ has size $k-1$ and lies inside at most $n - (k - 1) = n - k + 1$ sets in $\mathcal{F}$ (those of the form $B \cup \{i\}$ with $i \notin B$), bounding the right-hand side by $(n - k + 1)|\partial\mathcal{F}|$. The proof of (2) is dual, double-counting inclusion pairs between $\mathcal{F}$ and $\partial^+\mathcal{F}$.
\end{proof}

\begin{theorem}[LYM Inequality \cite{yamamoto1954,meshalkin1963,lubell1966}]
For every duplicate-free antichain $\mathcal{F}$ of subsets of $\mathrm{Fin}\,n$,
\[
\sum_{A \in \mathcal{F}} |A|! \, (n - |A|)! \le n!
\qquad (\texttt{lym\_inequality}),
\]
equivalently $\sum_{A \in \mathcal{F}} 1 / \binom{n}{|A|} \le 1$. Moreover, equality holds on every complete layer $\mathcal{L}_{n,k}$ with $k \le n$ (\texttt{lym\_layer\_tight}).
\end{theorem}
\begin{proof}
We proceed by induction on an upper bound $m \le n$ for $\max_{A \in \mathcal{F}} |A|$ (\texttt{lym\_aux}). For $m = 0$, every member of $\mathcal{F}$ is $\emptyset$, so $|\mathcal{F}| \le 1$ and the sum is at most $w_n(0) = n!$. For $m + 1 \le n$, partition $\mathcal{F} = \mathcal{F}_{\mathrm{top}} \sqcup \mathcal{F}_{\mathrm{rest}}$ where $\mathcal{F}_{\mathrm{top}} = \{A \in \mathcal{F} : |A| = m + 1\}$, and form $\mathcal{F}' := \partial\mathcal{F}_{\mathrm{top}} \mathbin{+\!\!+} \mathcal{F}_{\mathrm{rest}}$. Because $\mathcal{F}$ is an antichain, $\partial\mathcal{F}_{\mathrm{top}}$ is disjoint from $\mathcal{F}_{\mathrm{rest}}$, $\mathcal{F}'$ is a duplicate-free antichain, and every member of $\mathcal{F}'$ has size at most $m$. By \texttt{local\_lym\_lower} and \texttt{weight\_step},
\[
|\mathcal{F}_{\mathrm{top}}| \, w_n(m + 1) \le |\partial\mathcal{F}_{\mathrm{top}}| \, w_n(m).
\]
Replacing $\mathcal{F}_{\mathrm{top}}$ by $\partial\mathcal{F}_{\mathrm{top}}$ therefore does not decrease the total weight, and the induction hypothesis applied to $\mathcal{F}'$ yields the bound $n!$. On a complete layer $\mathcal{L}_{n,k}$, the sum equals $|\mathcal{L}_{n,k}| w_n(k) = \binom{n}{k} w_n(k) = n!$.
\end{proof}

\begin{theorem}[Sperner's Theorem and Tightness \cite{sperner1928}]
Every duplicate-free antichain $\mathcal{F}$ of subsets of $\mathrm{Fin}\,n$ satisfies
\[
|\mathcal{F}| \le \binom{n}{\lfloor n/2 \rfloor}
\qquad (\texttt{sperner\_theorem}).
\]
The middle layer $\mathcal{L}_{n,\lfloor n/2 \rfloor}$ is a duplicate-free antichain achieving exact equality (\texttt{sperner\_tight}), and no duplicate-free antichain can exceed $|\mathcal{L}_{n,\lfloor n/2 \rfloor}|$ (\texttt{sperner\_maximal\_layer}).
\end{theorem}
\begin{proof}
Since $w_n(\lfloor n/2 \rfloor) \le w_n(|A|)$ for every $A \subseteq \mathrm{Fin}\,n$, combining with \texttt{lym\_inequality} and \texttt{choose\_mul\_fact} gives
\[
|\mathcal{F}| \, w_n(\lfloor n/2 \rfloor) \le \sum_{A \in \mathcal{F}} w_n(|A|) \le n! = \binom{n}{\lfloor n/2 \rfloor} w_n(\lfloor n/2 \rfloor).
\]
Cancelling the strictly positive factor $w_n(\lfloor n/2 \rfloor)$ concludes the proof. Every uniform family is an antichain (\texttt{isAntichain\_of\_uniform}), so $\mathcal{L}_{n,\lfloor n/2 \rfloor}$ attains the bound by \texttt{FinSet.layer\_length}.
\end{proof}

\section{Katona's Cyclic Lemma and the Erd\H{o}s--Ko--Rado Theorem}

We enumerate all $n!$ permutations of $\mathrm{Fin}\,n$ as duplicate-free lists of length $n$ via recursive insertion \texttt{insertAll} and \texttt{allPerms}, proving \texttt{allPerms\_length} ($|\mathrm{allPerms}(L)| = |L|!$), duplicate-freeness (\texttt{allPerms\_nodup}), and exact membership characterization (\texttt{mem\_allPerms\_props} and \texttt{mem\_allPerms\_of\_props}). For a list $\pi$ of length $n$, we define left cyclic rotation \texttt{rotateLeft} and the $k$-element cyclic arc $\mathrm{arc}(\pi, s, k) \in \mathrm{FinSet}\,n$ formed by the elements $\pi[(s + j) \bmod n]$ for $0 \le j < k$ (\texttt{cyclicSlice}, \texttt{arc}).

\begin{lemma}[Arc Counting by Rotational Symmetry]
For any $k \le n$, any $s \in \mathbb{N}$, and any $A : \mathrm{FinSet}\,n$ with $|A| = k$, the number of permutations $\pi \in \mathrm{allPerms}(\mathrm{finRange}\,n)$ satisfying $\mathrm{arc}(\pi, s, k) = A$ is exactly $k!(n-k)!$ (\texttt{count\_perms\_arc}).
\end{lemma}
\begin{proof}
For $s = 0$, a permutation satisfies $\mathrm{arc}(\pi, 0, k) = A$ iff its first $k$ elements permute $A$ and its remaining $n-k$ elements permute $A^c$, establishing a bijection with $\mathrm{allPerms}(A) \times \mathrm{allPerms}(A^c)$ of cardinality $k!(n-k)!$ (\texttt{count\_perms\_arc\_zero}). For arbitrary $s$, \texttt{rotateLeft $\cdot$ $s$} is a bijection on $\mathrm{allPerms}(\mathrm{finRange}\,n)$ satisfying $\mathrm{arc}(\mathrm{rotateLeft}\,\pi\,s, 0, k) = \mathrm{arc}(\pi, s, k)$ (\texttt{arc\_rotateLeft}).
\end{proof}

\begin{lemma}[Katona's Cyclic Lemma \cite{katona1972}]
Let $1 \le k$ and $2k \le n$, let $\pi$ be a duplicate-free list of length $n$ over $\mathrm{Fin}\,n$, and let $\mathcal{F}$ be an intersecting family of subsets of $\mathrm{Fin}\,n$. Then
\[
|\{s \in \{0,\dots,n-1\} : \mathrm{arc}(\pi, s, k) \in \mathcal{F}\}| \le k
\qquad (\texttt{katona\_cyclic\_lemma}).
\]
\end{lemma}
\begin{proof}
Let $I$ be the set of valid starting indices $s < n$. If $I$ is empty, $0 \le k$ holds trivially. Otherwise choose $s_0 \in I$, replace $\pi$ by $\sigma := \mathrm{rotateLeft}\,\pi\,s_0$, and let $J$ be the shifted set of valid starting indices for $\sigma$. Modular shift $s \mapsto (s + (n - s_0 \bmod n)) \bmod n$ injects $I$ into $J$ with $0 \in J$. Because $\mathcal{F}$ is intersecting and $\sigma$ is duplicate-free, two cyclic arcs at indices $a \le b < n$ are disjoint whenever $a + k \le b$ and $b + k \le a + n$ (\texttt{arc\_disjoint\_of\_sep}). Thus every $s \in J$ satisfies either $s < k$ or $s > n - k$. Define $\varphi(s) := s$ if $s < k$ and $\varphi(s) := s - (n - k)$ otherwise. Then $\varphi$ maps $J$ into $\{0,\dots,k-1\}$. Moreover, $\varphi$ is injective on $J$: if $s_1 < k \le s_2$ and $\varphi(s_1) = \varphi(s_2)$, then $s_2 = n - k + s_1$, so $s_1 + k \le s_2$ (since $2k \le n$) and $s_2 + k = s_1 + n$, forcing $\mathrm{arc}(\sigma, s_1, k)$ and $\mathrm{arc}(\sigma, s_2, k)$ to be disjoint, contradiction. Hence $|I| \le |J| \le k$ by \texttt{length\_le\_of\_inj\_map}.
\end{proof}

\begin{theorem}[Erd\H{o}s--Ko--Rado Theorem and Tightness \cite{ekr1961}]
Let $1 \le k$ and $2k \le n$. Every duplicate-free $k$-uniform intersecting family $\mathcal{F}$ of subsets of $\mathrm{Fin}\,n$ satisfies
\[
|\mathcal{F}| \le \binom{n-1}{k-1}
\qquad (\texttt{erdos\_ko\_rado}).
\]
Moreover, for any $x \in \mathrm{Fin}\,n$ and any $1 \le k \le n$, the star family $\mathcal{S}_{n,k}(x) := \{A \in \mathcal{L}_{n,k} : x \in A\}$ (\texttt{starFamily}) is duplicate-free, $k$-uniform, intersecting, and has exact cardinality $\binom{n-1}{k-1}$ (\texttt{starFamily\_length}, \texttt{erdos\_ko\_rado\_tight}).
\end{theorem}
\begin{proof}
We double-count triples $(\pi, s, A)$ with $\pi \in \mathrm{allPerms}(\mathrm{finRange}\,n)$, $s < n$, $A \in \mathcal{F}$, and $\mathrm{arc}(\pi, s, k) = A$. Summing first over $(\pi, s)$ for fixed $A \in \mathcal{F}$ gives $|\mathcal{F}| \cdot n \, k!(n-k)!$ by \texttt{count\_perms\_arc}. Summing first over $(s, A)$ for fixed $\pi$, duplicate-freeness of $\mathcal{F}$ ensures each arc matches at most one $A \in \mathcal{F}$, so \texttt{katona\_cyclic\_lemma} bounds the inner sum by $k$, yielding total bound $n! \, k$. Writing $n! = n(n-1)!$ and $k! = k(k-1)!$, cancelling $nk > 0$, substituting $(n-1)! = \binom{n-1}{k-1}(k-1)!(n-k)!$, and cancelling the positive factorial product yields $|\mathcal{F}| \le \binom{n-1}{k-1}$.

For the star family, every two members share $x$, so it is intersecting. Coordinate swaps induce bijections showing $|\mathcal{S}_{n,k}(y)|$ is independent of $y \in \mathrm{Fin}\,n$ (\texttt{starFamily\_length\_eq}). Double-counting incidences $(A, y)$ with $A \in \mathcal{L}_{n,k}$ and $y \in A$ gives $n|\mathcal{S}_{n,k}(x)| = k\binom{n}{k} = n\binom{n-1}{k-1}$ (\texttt{choose\_k\_mul}), whence $|\mathcal{S}_{n,k}(x)| = \binom{n-1}{k-1}$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{SpernerLYM.lean} (2{,}353 lines, 105{,}599 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide} calls, zero external imports, and zero custom axioms. Table~\ref{tab:axioms} lists all 24 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Double counting & \texttt{double\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
Injective length bound & \texttt{length\_le\_of\_inj\_map} & \texttt{propext, Classical.choice, Quot.sound} \\
Factorial identity & \texttt{choose\_mul\_fact} & \texttt{propext, Classical.choice, Quot.sound} \\
Closed-form binomial & \texttt{choose\_eq\_fact\_div} & \texttt{propext, Classical.choice, Quot.sound} \\
Binomial symmetry & \texttt{choose\_symm} & \texttt{propext, Classical.choice, Quot.sound} \\
Absorption identity & \texttt{choose\_succ\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Left unimodality & \texttt{choose\_mono\_left\_half} & \texttt{propext, Classical.choice, Quot.sound} \\
Right unimodality & \texttt{choose\_anti\_right\_half} & \texttt{propext, Classical.choice, Quot.sound} \\
Central binomial bound & \texttt{choose\_le\_central} & \texttt{propext, Classical.choice, Quot.sound} \\
Layer cardinality & \texttt{FinSet.layer\_length} & \texttt{propext, Classical.choice, Quot.sound} \\
Power set size $2^n$ & \texttt{FinSet.allSubsets\_length} & \texttt{propext, Classical.choice, Quot.sound} \\
Local LYM (lower) & \texttt{local\_lym\_lower} & \texttt{propext, Classical.choice, Quot.sound} \\
Local LYM (upper) & \texttt{local\_lym\_upper} & \texttt{propext, Classical.choice, Quot.sound} \\
LYM inequality & \texttt{lym\_inequality} & \texttt{propext, Classical.choice, Quot.sound} \\
LYM layer tightness & \texttt{lym\_layer\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
Sperner's theorem & \texttt{sperner\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Sperner tightness & \texttt{sperner\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
Maximal middle layer & \texttt{sperner\_maximal\_layer} & \texttt{propext, Classical.choice, Quot.sound} \\
Permutation count $n!$ & \texttt{allPerms\_length} & \texttt{propext, Quot.sound} \\
Cyclic arc count & \texttt{count\_perms\_arc} & \texttt{propext, Classical.choice, Quot.sound} \\
Katona cyclic lemma & \texttt{katona\_cyclic\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Erd\H{o}s--Ko--Rado & \texttt{erdos\_ko\_rado} & \texttt{propext, Classical.choice, Quot.sound} \\
Star family size & \texttt{starFamily\_length} & \texttt{propext, Classical.choice, Quot.sound} \\
EKR tightness & \texttt{erdos\_ko\_rado\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 24-declaration Lean~4.37.1 kernel axiom audit of \texttt{SpernerLYM.lean} (namespace \texttt{SpernerLYM}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}